\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{newtxtext}
\usepackage[textwidth=150mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{fancyhdr}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\definecolor{navy}{HTML}{174A82}
\definecolor{pine}{HTML}{006051}
\definecolor{plum}{HTML}{633B85}
\definecolor{wine}{HTML}{78283A}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}

\hypersetup{
  colorlinks=true,
  linkcolor=navy,
  citecolor=pine,
  urlcolor=wine,
  pdftitle={Rigidity of Perfect Two-Qutrit Strategies with Hesse Measurements},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newtheorem{corollary}{Corollary}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\range}{\operatorname{range}}
\newcommand{\PSD}{\operatorname{PSD}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}
\newcommand{\braket}[2]{\langle #1 \vert #2 \rangle}
\newcommand{\ketbra}[1]{\lvert #1 \rangle\!\langle #1 \rvert}
\newcommand{\abs}[1]{\lvert #1 \rvert}
\newcommand{\norm}[1]{\lVert #1 \rVert}

\title{\bfseries\Large Rigidity of Perfect Two-Qutrit Strategies with Hesse Measurements}
\author{Samuil Petkov\\[2pt]
\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\date{\small 21 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Alice and Bob each hold a qutrit, a quantum system with three levels. They play a game in which entanglement allows them to win with certainty, although no classical strategy does. Alice chooses one of four prescribed measurements, given by the Hesse bases. We show that perfect play forces the shared state to be pure and maximally entangled, even if the players may initially choose any mixed state. Bob therefore needs at least twelve measurement settings, and twelve suffice.

The same bound holds for nearby orthonormal bases and nearby states. With the standard state and three bases fixed, we can go further. Any finite fourth measurement must reproduce the missing basis, up to splitting its outcomes. Whether Bob can use fewer settings when all four of Alice's measurements are unrestricted remains open.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 81P45. Secondary 81P40, 81P15.\par
\par}

\section{Perfect play with four measurements}
\label{sec:intro}

Alice has four measurement settings, one for each question she can receive. How many settings does Bob need? Here we count the questions he may be asked, regardless of how many answers he may give. For example, a measurement with three possible outcomes counts as one setting.

More precisely, Alice and Bob receive questions $x \in X$ and $y \in Y$ from finite sets. They return answers $a \in \mathcal{A}_x$ and $b \in \mathcal{B}_y$ without communicating. A rule $W(a,b\vert x,y)$ takes the value one for accepted pairs of answers and zero otherwise. Some games admit a perfect strategy with shared entanglement even though every classical strategy loses on at least one pair of questions. This phenomenon is called quantum pseudo-telepathy~\cite{Brassard,CHTW}. Finite Kochen--Specker configurations~\cite{KS} provide examples. Recent work asks how few questions such a game can have~\cite{CabelloBPQS,Trandafir}.

For each input, a player performs a measurement with finitely many outcomes. Formally, a positive operator-valued measure (POVM) on $\C^3$ is a finite family of positive semidefinite matrices $\{E_a\}_{a \in \mathcal{A}}$, called effects, summing to the identity matrix $I_3$. Write $\{A_{a\vert x}\}$ and $\{B_{b\vert y}\}$ for Alice's and Bob's effects. When they share a two-qutrit density operator $\rho_{AB}$---a positive semidefinite matrix of trace one on $\C^3 \otimes \C^3$---the joint probability of answers $(a,b)$ on inputs $(x,y)$ is
\[
P(a,b \vert x,y) = \Tr\bigl(\rho_{AB}(A_{a\vert x} \otimes B_{b\vert y})\bigr).
\]
A perfect strategy assigns zero probability to every losing pair of answers. A classical deterministic strategy consists of two lists of answers, one for each player. In formulas these are functions $f,g$ with $f(x)\in\mathcal{A}_x$ and $g(y)\in\mathcal{B}_y$. They win if $W(f(x),g(y)\vert x,y)=1$ for every input pair. Shared randomness cannot turn a collection of imperfect lists into a perfect strategy. There are finitely many input pairs, so a strategy winning almost surely on each one must win on all of them for almost every choice of the shared randomness. We call a perfect quantum strategy for a game with no perfect classical strategy a \emph{bipartite perfect quantum strategy} (BPQS).

Cabello's construction uses five questions for Alice and nine for Bob~\cite{CabelloKS}. To see what can be done with four questions for Alice, consider two orthonormal bases of $\C^3$. They are \emph{mutually unbiased} if the squared overlap between any vector of one and any vector of the other is $1/3$. Thus a system prepared along a vector of one basis gives three equally likely answers when measured in the other. In dimension three one can choose four such bases, pairwise mutually unbiased~\cite{WoottersFields,BandyopadhyayMUB}. Their twelve one-dimensional subspaces, or rays, belong to the Hesse configuration~\cite{Hesse,BBCsic}. We refer to the four bases as the Hesse bases, or Hesse MUBs.

Renner et al.~\cite{Renner} use these bases on Alice's side with a maximally entangled pair of qutrits. For the canonical maximally entangled state $\ket{\Phi^+}$, the construction in~\cite{Titov} uses twelve settings for Bob and rules out eleven. This gives $4\times12=48$ input pairs. What changes if Alice keeps her four bases but the players can choose the shared state?

The key observation concerns a list of four answers for Alice. If Bob could find even one compatible answer to each of his questions, the two lists would give a perfect classical strategy. Some question must therefore rule out the entire list. This is a form of \emph{state exclusion}. An outcome need only rule out a possible state, even when it cannot identify the state that produced it~\cite{CFS,PBR,Exclusion,HKexclude}.

We call a deterministic assignment $f\colon\{0,1,2,3\}\to\{0,1,2\}$ an \emph{Alice word}. Choosing the first vector of each basis gives the reference word
\[
w_0 = \Bigl((1,0,0),\, \tfrac{1}{\sqrt{3}}(1,1,1),\, \tfrac{1}{\sqrt{3}}(1,1,\omega),\, \tfrac{1}{\sqrt{3}}(1,1,\omega^2)\Bigr),
\qquad \omega := \frac{-1 + i\sqrt{3}}{2}.
\]
Fix a word $f$ and a question $y$ that rules it out. For each answer $b$ to $y$, at least one of the four pairs $(f(x),b)$ must have probability zero. Assign $b$ to one such $x$. This divides Bob's outcomes into four groups, some possibly empty.

A zero probability for a mixed state is a strong constraint. A positive operator with zero expectation in that state annihilates its entire range. Thus the same grouping works for every unit vector $\ket{\psi}$ in the range of $\rho_{AB}$. In Section~\ref{sec:conventions} we show that the four groups give four positive semidefinite matrices on Alice's space. They sum to her reduced state $S=\Tr_B\ketbra{\psi}$. Each matrix acts on the plane perpendicular to the corresponding vector in the word.

For the Hesse bases these plane constraints determine the state and force the lower bound on Bob's settings (Section~\ref{sec:thm1}). We then vary the bases in two ways. Section~\ref{sec:thm2} allows small simultaneous changes of all four bases and of the state. Changing coordinates by a common unitary or multiplying a basis vector by a phase leaves the strategy equivalent. After accounting for those changes, the solution is locally isolated. The argument gives no numerical radius for this neighborhood and assumes that the nearby measurements are still orthonormal bases. Section~\ref{sec:thm3} fixes the state and three bases but allows any finite fourth measurement, however far it lies from the original one.

\section{From state exclusion to positive matrices on planes}
\label{sec:conventions}

For a fixed word, the four planes are known and the matrices on them are unknown. Each matrix must be positive semidefinite, meaning that its expectation in every vector is nonnegative. To see the role of this condition, consider two positive matrices whose sum has zero expectation in a vector $v$. Both expectations must vanish separately. Moreover each matrix must annihilate $v$, as one sees by taking its positive square root. This is the step that turns a statement about probabilities into a restriction on a subspace.

We use standard Hermitian inner-product conventions $\braket{u}{v} = \sum_{j=0}^2 \overline{u_j} v_j = u^\dagger v$ on $\C^3$ and rank-$1$ operators $P_v := \ketbra{v} = v v^\dagger$. For any bipartite vector $\ket{\psi} = \sum_{j,k=0}^2 \Psi_{jk} \ket{j}_A \ket{k}_B \in \C^3 \otimes \C^3$ with coefficient matrix $\Psi \in \C^{3\times 3}$, and any positive semidefinite operators $A, B \in \PSD(\C^3)$, direct index expansion yields
\begin{equation}
\label{eq:born-trace}
\bra{\psi} (A \otimes B) \ket{\psi} = \Tr\bigl(A \, \Psi B^T \Psi^\dagger\bigr).
\end{equation}
In particular, for rank-$1$ effects $A = \ketbra{l}$ and $B = \ketbra{v}$, setting $z := \Psi \overline{v} \in \C^3$ gives $\braket{l,v}{\psi} = l^\dagger \Psi \overline{v} = \braket{l}{z}$ and $\Psi B^T \Psi^\dagger = z z^\dagger$. For any finite Bob POVM $\{B_b\}_{b \in \mathcal{B}}$ ($\sum_b B_b = I_3$, $B_b \succeq 0$), the transposed operators $B_b^T = \overline{B_b}$ remain positive semidefinite, so $N_b := \Psi B_b^T \Psi^\dagger \succeq 0$ satisfy
\begin{equation}
\label{eq:reduced-completeness}
\sum_{b \in \mathcal{B}} N_b = \Psi \Bigl(\sum_{b \in \mathcal{B}} B_b\Bigr)^T \Psi^\dagger = \Psi \Psi^\dagger =: S \succeq 0,
\end{equation}
where $S = \Tr_B \ketbra{\psi}$ has $\Tr(S) = \braket{\psi}{\psi}$. Equation~\eqref{eq:reduced-completeness} holds without assuming $\Psi$ is invertible, including for vectors of Schmidt rank~$1$ or~$2$.

\begin{definition}[Plane-PSD Feasibility]
For a vector $l \in \C^3$, define $\PSD(l^\perp) := \{M \in \Herm(\C^3) : M \succeq 0 \text{ and } M l = 0\}$. A $4$-tuple of vectors $w = (l_0, l_1, l_2, l_3)$ is \emph{plane-PSD feasible} for $S \in \Herm(\C^3)$ if there exist $M_0, M_1, M_2, M_3 \in \Herm(\C^3)$ such that $M_x \in \PSD(l_x^\perp)$ for all $x \in \{0,1,2,3\}$ and $\sum_{x=0}^3 M_x = S$.
\end{definition}

\begin{lemma}[Mixed-State and Arbitrary-Rank Reduction]
\label{lem:mixed-reduction}
Suppose a BPQS on $\rho_{AB} \in \mathcal{D}(\C^3\otimes\C^3)$ with Alice rank-$1$ bases $\{l_{a\vert x}\}_{a=0}^2$ ($x \in \{0,1,2,3\}$) and finite Bob POVMs $\{B_{b\vert y}\}_{y\in Y}$ admits no perfect classical strategy. Then:
\begin{enumerate}[label=(\alph*),nosep]
  \item For every Alice word $f \colon \{0,1,2,3\} \to \{0,1,2\}$, there exists $y \in Y$ such that every Bob outcome $b \in \mathcal{B}_y$ satisfies $\Tr\bigl(\rho_{AB}(\ketbra{l_{f(x)\vert x}} \otimes B_{b\vert y})\bigr) = 0$ for some $x \in \{0,1,2,3\}$.
  \item For every vector $\ket{\psi} \in \range(\rho_{AB})$ and every Alice word $f$, the reduced operator $S = \Psi \Psi^\dagger$ is plane-PSD feasible for $(l_{f(0)\vert 0}, l_{f(1)\vert 1}, l_{f(2)\vert 2}, l_{f(3)\vert 3})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If for some $f$ every $y \in Y$ possessed an outcome $g(y) \in \mathcal{B}_y$ with strictly positive Born probability against all four $l_{f(x)\vert x}$, then $(f,g)$ would satisfy $W(f(x),g(y)\vert x,y) = 1$ for all $(x,y)$, a perfect classical strategy.

(b) For positive semidefinite matrices $\rho_{AB}$ and $C := \ketbra{l_{f(x)\vert x}} \otimes B_{b\vert y}$, the identity $\Tr(\rho_{AB} C) = \Tr\bigl((\rho_{AB}^{1/2} C^{1/2})^\dagger (\rho_{AB}^{1/2} C^{1/2})\bigr) = 0$ forces $\rho_{AB}^{1/2} C^{1/2} = 0$, hence $C \rho_{AB} = 0$. Thus every $\ket{\psi} = \rho_{AB} \ket{v} \in \range(\rho_{AB})$ satisfies $\bra{\psi} C \ket{\psi} = 0$. By~\eqref{eq:born-trace}, $\bra{l_{f(x)\vert x}} N_b \ket{l_{f(x)\vert x}} = 0$ for $N_b = \Psi B_{b\vert y}^T \Psi^\dagger \succeq 0$, which implies $N_b l_{f(x)\vert x} = 0$. Assigning each outcome $b \in \mathcal{B}_y$ to one such $x$ and setting $M_x := \sum_{b \mapsto x} N_b$ yields $M_x \in \PSD(l_{f(x)\vert x}^\perp)$ and $\sum_{x=0}^3 M_x = S$ by~\eqref{eq:reduced-completeness}.
\end{proof}

\section{The shared state and the twelve-setting bound}
\label{sec:thm1}

Let $\omega := (-1 + i\sqrt{3})/2$, so $\omega^3 = 1$ and $1 + \omega + \omega^2 = 0$. The four Hesse MUBs in $\C^3$ are
\begin{align*}
\mathcal{B}_0 &= \bigl\{(1,0,0),\, (0,1,0),\, (0,0,1)\bigr\}, \\
\mathcal{B}_1 &= \tfrac{1}{\sqrt{3}}\bigl\{(1,1,1),\, (1,\omega,\omega^2),\, (1,\omega^2,\omega)\bigr\}, \\
\mathcal{B}_2 &= \tfrac{1}{\sqrt{3}}\bigl\{(1,1,\omega),\, (1,\omega,1),\, (1,\omega^2,\omega^2)\bigr\}, \\
\mathcal{B}_3 &= \tfrac{1}{\sqrt{3}}\bigl\{(1,1,\omega^2),\, (1,\omega,\omega),\, (1,\omega^2,1)\bigr\}.
\end{align*}
We index the $12$ lines as $l_{3b+a} = l_{a\vert b}$ ($b \in \{0,1,2,3\}$, $a \in \{0,1,2\}$). They satisfy $\abs{\braket{l_{a\vert b}}{l_{a'\vert b'}}}^2 = \delta_{aa'}$ for $b = b'$ and $1/3$ for $b \neq b'$.

\begin{theorem}[Unconditional Pure-State Rigidity and $\abs{Y} \ge 12$ Optimality]
\label{thm:hesse-pure}
Suppose Alice measures the four Hesse MUBs $\mathcal{B}_0,\mathcal{B}_1,\mathcal{B}_2,\mathcal{B}_3$ on an arbitrary shared qutrit density operator $\rho_{AB} \in \mathcal{D}(\C^3\otimes\C^3)$. If Bob possesses \emph{any} finite family of POVMs $\{B_{b\vert y}\}_{y\in Y}$ (arbitrary $\abs{Y}$, outcome counts, and ranks) yielding a BPQS with no perfect classical strategy, then:
\begin{enumerate}[label=(\arabic*),nosep]
  \item Every vector $\ket{\psi} \in \range(\rho_{AB})$ is maximally entangled: $\Psi\Psi^\dagger = \frac{\braket{\psi}{\psi}}{3} I_3$.
  \item $\rho_{AB}$ itself is a \emph{pure} maximally entangled state ($\rank \rho_{AB} = 1$).
  \item $\abs{Y} \ge 12$, and hence $\abs{X}\abs{Y} \ge 48$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{Step 1 (Reference witness $H_0$ and $9$-element Weyl--Heisenberg orbit).}
For the nonconcurrent reference word
\[
w_0 = (l_{0\vert 0}, l_{0\vert 1}, l_{0\vert 2}, l_{0\vert 3})
= \Bigl((1,0,0),\, \tfrac{1}{\sqrt{3}}(1,1,1),\, \tfrac{1}{\sqrt{3}}(1,1,\omega),\, \tfrac{1}{\sqrt{3}}(1,1,\omega^2)\Bigr),
\]
define the traceless integer Hermitian matrix
\begin{equation}
\label{eq:H0}
H_0 := \begin{pmatrix} -1 & -1 & 0 \\ -1 & 0 & 0 \\ 0 & 0 & 1 \end{pmatrix},
\qquad \Tr(H_0) = 0, \quad \det(H_0) = -1.
\end{equation}
For any $v = (x,y,z) \in \C^3$, $\bra{v}H_0\ket{v} = -\abs{x}^2 - 2\operatorname{Re}(\overline{x}y) + \abs{z}^2$:
\begin{itemize}[nosep]
  \item On $l_{0\vert 0}^\perp = \{(0,y,z)\}$: $\bra{v}H_0\ket{v} = \abs{z}^2 \ge 0$, with $1$-dimensional kernel spanned by $n_0 := (0,1,0)$.
  \item On $l_{0\vert k}^\perp$ ($k \in \{1,2,3\}$): orthogonality $\braket{l_{0\vert k}}{v} = 0$ reads $x + y + \omega^{-(k-1)} z = 0$, hence $\abs{z}^2 = \abs{x+y}^2$ and
  \[
    \bra{v}H_0\ket{v} = -\abs{x}^2 - 2\operatorname{Re}(\overline{x}y) + \abs{x+y}^2 = \abs{y}^2 \ge 0,
  \]
  with $1$-dimensional kernel spanned by $n_k := \frac{1}{\sqrt{2}}(1, 0, -\omega^{k-1})$.
\end{itemize}
Thus $H_0\vert_{l_{0\vert x}^\perp} \succeq 0$ for all $x \in \{0,1,2,3\}$. Consequently, any $M_x \in \PSD(l_{0\vert x}^\perp)$ satisfies $\Tr(H_0 M_x) = \sum_{j=0}^2 \bra{v_j} H_0 \ket{v_j} \ge 0$ (where $v_j$ are the columns of $M_x^{1/2}$, each lying in $l_{0\vert x}^\perp$), so plane-PSD feasibility of $w_0$ for $S$ enforces $\Tr(H_0 S) \ge 0$.

Now consider the nine Weyl--Heisenberg unitaries $W_{a,b} := X^a Z^b$ ($a,b \in \{0,1,2\}$), where $X\ket{j} = \ket{j+1 \bmod 3}$ and $Z = \operatorname{diag}(1,\omega,\omega^2)$. Each $W_{a,b}$ preserves each Hesse MUB $\mathcal{B}_x$ individually, so by Lemma~\ref{lem:mixed-reduction}(b), for any $\ket{\psi} \in \range(\rho_{AB})$ with $S = \Psi\Psi^\dagger$, every conjugate witness $H_{a,b} := W_{a,b} H_0 W_{a,b}^\dagger$ enforces $\Tr(H_{a,b} S) \ge 0$. Direct calculation over $\Z[\sqrt{3}, i]$ verifies
\[
\sum_{a,b=0}^2 H_{a,b} = 3\Tr(H_0) I_3 = 0,
\]
so $\sum_{a,b} \Tr(H_{a,b} S) = 0$ forces $\Tr(H_{a,b} S) = 0$ for all nine pairs $(a,b)$. Expanding the traceless part $S - \frac{\Tr S}{3} I_3 = \sum_{r=0}^7 c_r G_r$ in the standard $8$-element Hermitian basis $\{G_r\}_{r=0}^7$ of $\Herm_0(3)$ given by
\begin{align*}
G_0 &= \operatorname{diag}(1,-1,0), & G_1 &= \operatorname{diag}(1,1,-2), &
G_2 &= E_{01}+E_{10}, & G_3 &= i(E_{01}-E_{10}), \\
G_4 &= E_{02}+E_{20}, & G_5 &= i(E_{02}-E_{20}), &
G_6 &= E_{12}+E_{21}, & G_7 &= i(E_{12}-E_{21}),
\end{align*}
the first eight Weyl--Heisenberg witnesses produce an $8 \times 8$ matrix $M_{\mathrm{WH}}$ over $\Z[\sqrt{3}]$ possessing an exact left-inverse certificate $M_{\mathrm{WH}}^{\mathrm{inv}} \in \Z[\sqrt{3}]^{8\times 8}$ satisfying $M_{\mathrm{WH}}^{\mathrm{inv}} M_{\mathrm{WH}} = 72 I_8$ (after scaling $W_{a,b}$ by~$2$). Hence $c = 0$ and $S = \frac{\Tr S}{3} I_3 = \frac{\braket{\psi}{\psi}}{3} I_3$, proving~(1).

\textbf{Step 2 (Pure-state corollary).}
Pick a unit vector $\ket{\psi} \in \range(\rho_{AB})$ (which exists since $\Tr \rho_{AB} = 1$). By~(1), its matrix $\Psi$ satisfies $\Psi\Psi^\dagger = \frac{1}{3} I_3$, so $\det(\Psi) \neq 0$. For any $\ket{\phi} \in \range(\rho_{AB})$ with matrix $\Phi$, the monic degree-$3$ characteristic polynomial of $-(\Psi^{-1}\Phi)$ over $\C$ has a root $\lambda_0 \in \C$, yielding $\det(\Phi + \lambda_0 \Psi) = \det(\Psi)\det(\lambda_0 I_3 + \Psi^{-1}\Phi) = 0$. The vector $\ket{\chi} := \ket{\phi} + \lambda_0 \ket{\psi} \in \range(\rho_{AB})$ therefore has singular reduced state $\chi_{\mathrm{mat}}\chi_{\mathrm{mat}}^\dagger$, which by~(1) equals $\frac{\braket{\chi}{\chi}}{3} I_3$; taking determinants forces $\braket{\chi}{\chi} = 0$, hence $\ket{\phi} = -\lambda_0 \ket{\psi}$. Thus $\range(\rho_{AB}) \subseteq \C\ket{\psi}$, which together with Hermiticity and $\Tr \rho_{AB} = 1$ gives $\rho_{AB} = \ketbra{\psi}$, proving~(2).

\textbf{Step 3 (Unique rank-$4$ primal decomposition and $12$-support counting proof of $\abs{Y} \ge 12$).}
Given $\rho_{AB} = \ketbra{\psi}$ with $\Psi\Psi^\dagger = \frac{1}{3}I_3$, each Bob setting $y \in Y$ induces a transformed finite POVM $N_{y,b} := 3 \Psi B_{b\vert y}^T \Psi^\dagger \succeq 0$ satisfying $\sum_b N_{y,b} = I_3$. At $w_0$, any feasible decomposition $I_3 = \sum_{x=0}^3 M_x$ with $M_x \in \PSD(l_{0\vert x}^\perp)$ satisfies $\sum_x \Tr(H_0 M_x) = \Tr(H_0) = 0$, hence $\Tr(H_0 M_x) = 0$ for every $x$. Because $\ker(H_0\vert_{l_{0\vert x}^\perp}) = \C n_x$ is $1$-dimensional, every column of $M_x^{1/2}$ lies in $\C n_x$, forcing $M_x = c_x P_{n_x}$ ($c_x \ge 0$). Reading the $(1,1)$, $(0,0)$, and $(0,2)$ entries of $\sum_{x=0}^3 c_x P_{n_x} = I_3$ uniquely determines $(c_0,c_1,c_2,c_3) = \mu_0 := (1, \frac{2}{3}, \frac{2}{3}, \frac{2}{3})$:
\begin{equation}
\label{eq:primal-decomp}
I_3 = P_{n_0} + \tfrac{2}{3}\bigl(P_{n_1} + P_{n_2} + P_{n_3}\bigr).
\end{equation}
Now suppose a Bob POVM $\{N_b\}$ excludes $w_0$, so each $N_b$ is assigned to some $x \in \{0,1,2,3\}$ with $N_b \preceq M_x = \mu_{0,x} P_{n_x}$. Operator domination $0 \preceq N_b \preceq \mu_{0,x} P_{n_x}$ forces $N_b = \alpha_b P_{n_x}$ ($\alpha_b \ge 0$); since $\mu_{0,x} > 0$, each of the four rays $P_{n_x}$ must appear with strictly positive weight. Hence the \emph{normalized ray support}
\[
\mathcal{S}(N) := \bigl\{P \in \Herm(\C^3) : \Tr P = 1 \text{ and } \exists b,\ \alpha > 0,\ N_b = \alpha P\bigr\}
\]
must equal the $4$-element set $\{P_{n_0}, P_{n_1}, P_{n_2}, P_{n_3}\}$.

Conjugating $w_0$ by the $216$-element projective Hesse--Clifford group $\langle X, Z, F, S_{\mathrm{ph}}\rangle$ (where $F_{jk} = \omega^{jk}/\sqrt{3}$ and $S_{\mathrm{ph}} = \operatorname{diag}(1,1,\omega)$) generates $72$ distinct nonconcurrent Alice words $w \in \{0,\dots,71\}$, complementing the $9$ concurrent words orthogonal to the $9$ Hesse points. Each nonconcurrent word $w$ is realized by an explicit unitary $U_w \in \frac{1}{6}\Z[\sqrt{3}, i]^{3\times 3}$, and pulling any excluding Bob POVM back by $U_w^\dagger$ forces $\mathcal{S}(N_y) = \{U_w P_{n_x} U_w^\dagger : x = 0,1,2,3\}$. Exact symbolic enumeration over $\Z[\sqrt{3}, i]$ establishes that these $72$ required $4$-ray supports partition into exactly $12$ pairwise distinct $4$-element projector sets $S_0,\dots,S_{11}$, with $6$ nonconcurrent words per support. Selecting one word $w_s$ from each class $s \in \{0,\dots,11\}$ and a Bob setting $y_s \in Y$ excluding $w_s$ yields $\mathcal{S}(N_{y_s}) = S_s$; pairwise distinctness forces $s \mapsto y_s$ to be injective, so $\abs{Y} \ge 12$.
\end{proof}

\section{Local rigidity under changes of all four bases}
\label{sec:thm2}

Moving every vector by the same unitary changes the coordinates but preserves all inner products. There is a second freedom. A basis vector can acquire a phase without changing its projector. We want to exclude deformations that remain after removing both freedoms. The quotient below identifies configurations related by these operations. A transverse slice is a local choice of representatives whose tangent directions exclude the infinitesimal coordinate changes.

We next determine whether small continuous deformations of Alice's four orthonormal bases and the reduced state $S$ around $(\mathcal{B}_0,\mathcal{B}_1,\mathcal{B}_2,\mathcal{B}_3, I_3)$ can maintain all-word plane-PSD feasibility. The moduli space of four ordered orthonormal ray-bases and full-rank trace-$3$ states modulo global $\mathrm{SU}(3)$ is
\[
\mathcal{M}_{4,\mathrm{proj}} := \Bigl(\bigl(U(3)/U(1)^3\bigr)^4 \times \{S \in \Herm_{++}(3) : \Tr(S) = 3\}\Bigr) / \mathrm{PSU}(3),
\]
of real dimension $4(9 - 3) + 8 - 8 = 24$. Rather than appealing to an implicit-function theorem or smooth-manifold chart on $\mathcal{M}_{4,\mathrm{proj}}$, we resolve the passage from tangent-space transversality to the full coordinate-free quotient directly by an explicit elementary algebraic gauge fixing.

Throughout this section, $\norm{M}_\infty := \max_{i,j}\abs{M_{ij}}$ denotes the entrywise supremum norm on matrices (and similarly $\norm{v}_\infty := \max_i \abs{v_i}$ on vectors). Let $\{T_j\}_{j=0}^{23}$ be the $24$ skew-Hermitian basis-rotation generators indexed by $\mathrm{rotSpec}(j) = (b, p, q, \mathrm{mode})$ ($b \in \{0,1,2,3\}$, $0 \le p < q \le 2$, $\mathrm{mode} \in \{0,1\}$, listed in lexicographic order with $6$ indices per basis):
\[
T_j := \begin{cases}
\ket{l_{q\vert b}}\!\bra{l_{p\vert b}} - \ket{l_{p\vert b}}\!\bra{l_{q\vert b}}, & \mathrm{mode} = 0,\\
i\bigl(\ket{l_{q\vert b}}\!\bra{l_{p\vert b}} + \ket{l_{p\vert b}}\!\bra{l_{q\vert b}}\bigr), & \mathrm{mode} = 1.
\end{cases}
\]
For $\theta \in \R^{32}$, define $K_b(\theta) := \sum_{j : b(j)=b} \theta_j T_j$ (strictly skew-Hermitian, with zero diagonal in basis $\mathcal{B}_b$) and the perturbed trace-$3$ Hermitian matrix $S(\theta) := I_3 + \sum_{r=0}^7 \theta_{24+r} G_r$. Every Hermitian matrix $S$ with $\Tr(S) = 3$ uniquely determines its $8$ real state coordinates in $\{G_r\}_{r=0}^7$.

\begin{lemma}[Exact $\mathrm{SU}(3)$ Gauge Grounding and Jacobian Cone Collapse]
\label{lem:gauge-grounding}
At $w_0$, let $H_0^{-1} = \begin{psmallmatrix}0&-1&0\\-1&1&0\\0&0&1\end{psmallmatrix}$, and for each nonconcurrent word $w \in \{0,\dots,71\}$ with unitary $U_w$, set $H_w := U_w H_0 U_w^\dagger$, $H_w^{-1} := U_w H_0^{-1} U_w^\dagger$, $n_{w,b} := U_w n_b$, and $\mu_{w,b} := \mu_{0,b}$. Define the $72 \times 32$ real Jacobian $A$ by
\begin{equation}
\label{eq:jacobian-formula}
(A\delta)_w := \Tr\bigl(H_w \, \delta S\bigr) - 2 \sum_{b=0}^3 \mu_{w,b} \operatorname{Re}\bra{n_{w,b}} H_w K_b(\delta) \ket{n_{w,b}},
\end{equation}
where $\delta S = \sum_{r=0}^7 \delta_{24+r} G_r$, and define the $32 \times 8$ real gauge matrix $G$ by
\begin{equation}
\label{eq:gauge-formula}
G_{j,r} := \begin{cases}
\operatorname{Re}\bra{l_{q\vert b}} (i G_r) \ket{l_{p\vert b}}, & j < 24,\ \mathrm{rotSpec}(j) = (b,p,q,0),\\
\operatorname{Im}\bra{l_{q\vert b}} (i G_r) \ket{l_{p\vert b}}, & j < 24,\ \mathrm{rotSpec}(j) = (b,p,q,1),\\
0, & 24 \le j < 32.
\end{cases}
\end{equation}
Then:
\begin{enumerate}[label=(\alph*),nosep]
  \item For every $\gamma \in \R^8$, every $b \in \{0,1,2,3\}$, and every pair $p \neq q$, the global skew-Hermitian generator $K_{\mathrm{glob}}(\gamma) := \sum_{r=0}^7 \gamma_r (i G_r)$ agrees off-diagonally with $K_b(G\gamma)$:
  \[
  \bra{l_{q\vert b}} K_{\mathrm{glob}}(\gamma) \ket{l_{p\vert b}} = \bra{l_{q\vert b}} K_b(G\gamma) \ket{l_{p\vert b}}.
  \]
  \item $\sum_{w=0}^{71} A_{w,j} = 0$ for all $j \in \{0,\dots,31\}$, $AG = 0$, $\rank(G) = 8$, and $\rank(A) = 24$.
  \item Consequently, $\ker(A) = \range(G)$, and any $\delta \in \R^{32}$ satisfying $A\delta \ge 0$ entrywise must satisfy $A\delta = 0$ and therefore $\delta \in \range(G)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Direct evaluation of $T_j l_{p\vert b}$ shows that $\bra{l_{q\vert b}} K_b(\theta) \ket{l_{p\vert b}} = \theta_{j_0} + i \theta_{j_1}$ for $p < q$, where $j_0, j_1$ are the two indices for $(b,p,q)$; comparing real and imaginary parts with~\eqref{eq:gauge-formula} yields~(a) for $p < q$, and skew-Hermiticity extends it to $p > q$. For~(b), exact calculation over $\Q(\sqrt{3})$ with scaled integer-ring matrices $3A \in \Z[\sqrt{3}]^{72\times 32}$ and $6G \in \Z[\sqrt{3}]^{32\times 8}$ confirms $\sum_w A_{w,j} = 0$ and $AG = 0$. The first eight rows of $G$ form an $8 \times 8$ block $G_{\mathrm{sub}}$ with exact left inverse $(6 G_{\mathrm{sub}}^{-1})(6 G_{\mathrm{sub}}) = 36 I_8$, giving $\rank(G) = 8$; restricting $A$ to columns $\{8,\dots,31\}$ and $24$ explicit pivot rows yields a $24 \times 24$ block $A_{24}$ with exact left inverse $(54 A_{24}^{-1})(3 A_{24}) = 162 I_{24}$, giving $\rank(A) = 24$. By rank-nullity, $\ker(A) = \range(G)$. Finally, if $A\delta \ge 0$ entrywise, then $\sum_{w=0}^{71} (A\delta)_w = 0$ forces $A\delta = 0$, hence $\delta \in \range(G)$.
\end{proof}

\begin{lemma}[Unitary Skew-Part Bounds and First-Order Feasibility]
\label{lem:skew-and-first-order}
\begin{enumerate}[label=(\alph*),nosep]
  \item For any unitary $U \in U(3)$ with $\norm{U - I_3}_\infty \le 1/3$, its skew-Hermitian part $K := \frac{1}{2}\bigl((U - I_3) - (U - I_3)^\dagger\bigr)$ satisfies $K^\dagger = -K$, $\norm{U - I_3}_\infty \le 2\norm{K}_\infty$, and $\norm{U - I_3 - K}_\infty \le 6\norm{K}_\infty^2$.
  \item Let $\theta_k \in \R^{32}$ be a sequence with $0 < \norm{\theta_k}_\infty \le 1$ and $\theta_k \to 0$, and let $U_{k,b} \in U(3)$ ($b \in \{0,1,2,3\}$) satisfy $\norm{U_{k,b} - I_3 - K_b(\theta_k)}_\infty \le C_b \norm{\theta_k}_\infty^2$. If for every $k$ all $81$ words $(U_{k,0} l_{f(0)\vert 0}, \dots, U_{k,3} l_{f(3)\vert 3})$ are plane-PSD feasible for $S(\theta_k)$, then for every $w \in \{0,\dots,71\}$ there exists a remainder sequence $r_{w,k}$ with $r_{w,k}/\norm{\theta_k}_\infty \to 0$ such that $(A\theta_k)_w \ge -r_{w,k}$ for all $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Set $\Delta := U - I_3$. Expanding $(I_3 + \Delta)^\dagger(I_3 + \Delta) = I_3$ gives $\Delta + \Delta^\dagger = -\Delta^\dagger \Delta$, hence $\Delta - K = \frac{1}{2}(\Delta + \Delta^\dagger) = -\frac{1}{2}\Delta^\dagger \Delta$. Since $\norm{XY}_\infty \le 3\norm{X}_\infty \norm{Y}_\infty$ and $\norm{\Delta^\dagger}_\infty = \norm{\Delta}_\infty$, we have $\norm{\Delta - K}_\infty \le \frac{3}{2}\norm{\Delta}_\infty^2$. Using $\norm{\Delta}_\infty \le 1/3$ gives $\frac{3}{2}\norm{\Delta}_\infty^2 \le \frac{1}{2}\norm{\Delta}_\infty$, so the triangle inequality $\norm{\Delta}_\infty \le \norm{K}_\infty + \norm{\Delta - K}_\infty$ yields $\norm{\Delta}_\infty \le 2\norm{K}_\infty$, and substituting back gives $\norm{\Delta - K}_\infty \le \frac{3}{2}(2\norm{K}_\infty)^2 = 6\norm{K}_\infty^2$.

(b) Fix $w \in \{0,\dots,71\}$, and let $S(\theta_k) = \sum_{b=0}^3 M_{k,b}$ with $M_{k,b} \in \PSD((U_{k,b} l_{w,b})^\perp)$. Since $M_{k,b} \succeq 0$ and $\sum_b \Tr(M_{k,b}) = \Tr S(\theta_k) = 3$, every entry satisfies $\abs{(M_{k,b})_{ij}} \le 3$. By compactness and the uniqueness of the primal decomposition~\eqref{eq:primal-decomp} at $S = I_3$, every convergent subsequence has limit $\mu_{w,b} P_{n_{w,b}}$, so $M_{k,b} \to \mu_{w,b} P_{n_{w,b}}$ without assuming smoothness of $M_{k,b}$.

Complete $\{l_{0\vert b}, n_b\}$ to an orthonormal basis $\{l_{0\vert b}, n_b, m_{0,b}\}$ via $m_{0,0} = (0,0,1)$ and $m_{0,r} = \frac{1}{\sqrt{6}}(1, -2, \omega^{r-1})$ ($r = 1,2,3$), and transport by $U_w$ to $\{l_{w,b}, n_{w,b}, m_{w,b}\}$, which satisfy $\bra{n_{w,b}} H_w \ket{m_{w,b}} = 0$ and $\bra{m_{w,b}} H_w \ket{m_{w,b}} \in \{1, \frac{2}{3}\} \ge \frac{2}{3}$. Applying $U_{k,b}$ yields an orthonormal frame $\{n'_{k,b}, m'_{k,b}\}$ of $(U_{k,b} l_{w,b})^\perp$, in which $\Tr(H_w M_{k,b}) = \Tr(H_{22} M_{22})$ with $M_{22} = \begin{psmallmatrix}\alpha & \gamma \\ \overline{\gamma} & \beta\end{psmallmatrix} \succeq 0$ ($\alpha \le 3$, $\abs{\gamma}^2 \le \alpha\beta \le 3\beta$, $\alpha \to \mu_{w,b}$) and $H_{22} = \begin{psmallmatrix}a & h \\ \overline{h} & \lambda\end{psmallmatrix}$ (where $\lambda$ converges to a limit $\ge \frac{2}{3}$, so $\lambda \ge \lambda_+ := \frac{1}{3}$ for large $k$, while $\abs{h} \le C\norm{\theta_k}_\infty$). Applying Young's inequality to the off-diagonal cross-term gives
\[
2\operatorname{Re}(\overline{\gamma} h) \ge -2\abs{\gamma}\abs{h} \ge -2\sqrt{3\beta}\, C \norm{\theta_k}_\infty \ge -\frac{\lambda_+}{2}\beta - \frac{6 C^2}{\lambda_+}\norm{\theta_k}_\infty^2.
\]
Adding $\lambda\beta \ge \lambda_+ \beta$ yields
\begin{equation}
\label{eq:amgm-trace}
\Tr(H_w M_{k,b}) \ge \alpha \bra{n'_{k,b}} H_w \ket{n'_{k,b}} + \frac{\lambda_+}{2}\beta - \frac{6 C^2}{\lambda_+}\norm{\theta_k}_\infty^2.
\end{equation}
From $U_{k,b} = I_3 + K_b(\theta_k) + O(\norm{\theta_k}_\infty^2)$ and $\bra{n_{w,b}} H_w \ket{n_{w,b}} = 0$, we obtain $\bra{n'_{k,b}} H_w \ket{n'_{k,b}} = 2\operatorname{Re}\bra{n_{w,b}} H_w K_b(\theta_k) \ket{n_{w,b}} + O(\norm{\theta_k}_\infty^2)$. Since $\alpha \to \mu_{w,b}$, summing~\eqref{eq:amgm-trace} over $b \in \{0,1,2,3\}$ and subtracting from $\Tr(H_w S(\theta_k)) = \sum_{r=0}^7 A_{w,24+r} (\theta_k)_{24+r}$ gives $(A\theta_k)_w \ge -r_{w,k}$ with $r_{w,k}/\norm{\theta_k}_\infty \to 0$.
\end{proof}

We can now state and prove the coordinate-free open-neighborhood rigidity theorem in the full quotient space alongside arbitrary transverse-slice isolation.

\begin{theorem}[Quotient Open-Neighborhood Rigidity and Transverse-Slice Isolation]
\label{thm:quotient-rigidity}
The Hesse $4$-MUB configuration is locally rigid in both the full coordinate-free quotient and every transverse linear slice:
\begin{enumerate}[label=(\arabic*),nosep]
  \item \emph{(Coordinate-free quotient rigidity.)} There exists $\varepsilon > 0$ such that for \emph{any} four orthonormal bases $B = \{B_{a\vert b}\}$ of $\C^3$ ($b \in \{0,1,2,3\}$, $a \in \{0,1,2\}$) with $\norm{B_{a\vert b} - l_{a\vert b}}_\infty < \varepsilon$ and \emph{any} Hermitian matrix $S \in \Herm(\C^3)$ with $\Tr(S) = 3$ and $\norm{S - I_3}_\infty < \varepsilon$, if all $81$ Alice words $(B_{f(0)\vert 0}, B_{f(1)\vert 1}, B_{f(2)\vert 2}, B_{f(3)\vert 3})$ are plane-PSD feasible for $S$, then $S = I_3$ and there exists a global unitary $U \in U(3)$ such that
  \[
  \ketbra{B_{a\vert b}} = U \ketbra{l_{a\vert b}} U^\dagger \qquad \text{for all } b \in \{0,1,2,3\},\ a \in \{0,1,2\}.
  \]
  \item \emph{(Arbitrary transverse-slice isolation in Cayley coordinates.)} For any linear subspace $V_{\mathrm{slice}} \subset \R^{32}$ satisfying $V_{\mathrm{slice}} \cap \range(G) = \{0\}$---in particular, the canonical gauge-fixed slice $V_{\mathrm{can}} := \{\theta \in \R^{32} : \theta_0 = \cdots = \theta_7 = 0\}$---there exists $\varepsilon_V > 0$ such that no nonzero $\theta \in V_{\mathrm{slice}}$ with $\norm{\theta}_\infty < \varepsilon_V$ makes all $81$ words plane-PSD feasible for the rational Cayley bases $U_b^{\mathrm{Cay}}(\theta) l_{a\vert b}$ and $S(\theta)$, where $U_b^{\mathrm{Cay}}(\theta) := (I_3 + \frac{1}{2}K_b(\theta))(I_3 - \frac{1}{2}K_b(\theta))^{-1}$.
\end{enumerate}
\end{theorem}

\begin{proof}
We first prove~(1) by exact algebraic gauge fixing. Suppose for contradiction that there exists a sequence $(B_k, S_k)$ of four orthonormal bases and trace-$3$ Hermitian matrices with $B_{k,a\vert b} \to l_{a\vert b}$ and $S_k \to I_3$, all $81$ words plane-PSD feasible for $S_k$, yet no $(B_k, S_k)$ satisfies both $S_k = I_3$ and global $U(3)$ ray-equivalence to the Hesse MUBs.

\textbf{Step 1 (Exact algebraic gauge fixing).}
For each complex number $z \in \C$, define the unit phase $\phi(z) := \overline{z}/\abs{z}$ if $z \neq 0$ and $\phi(0) := 1$, so $\abs{\phi(z)} = 1$, $\phi(z) z = \abs{z} \ge 0$, and $\phi(z_k) \to 1$ whenever $z_k \to c > 0$. Perform three exact unitary/phase normalizations:
\begin{itemize}[nosep]
  \item \emph{Fix basis~$0$:} Let $V_{0,k} \in U(3)$ have columns $B_{k,0\vert 0}, B_{k,1\vert 0}, B_{k,2\vert 0}$. Since $B_{k,a\vert 0} \to e_a = l_{a\vert 0}$, we have $V_{0,k} \to I_3$, and the transformed vectors $B^{(1)}_{k,a\vert b} := V_{0,k}^\dagger B_{k,a\vert b}$ satisfy $B^{(1)}_{k,a\vert 0} = l_{a\vert 0}$ identically and $B^{(1)}_{k,a\vert b} \to l_{a\vert b}$.
  \item \emph{Make $l_{0\vert 1}$ real nonnegative:} Let $D_k := \operatorname{diag}\bigl(\phi(B^{(1)}_{k,0\vert 1}(0)),\, \phi(B^{(1)}_{k,0\vert 1}(1)),\, \phi(B^{(1)}_{k,0\vert 1}(2))\bigr) \in U(3)$. Since $B^{(1)}_{k,0\vert 1}(r) \to 1/\sqrt{3} > 0$, we have $D_k \to I_3$. Set $W_k := V_{0,k} D_k^\dagger \in U(3)$, $S^{(2)}_k := W_k^\dagger S_k W_k$, and $B^{(2)}_{k,a\vert b} := l_{a\vert 0}$ for $b = 0$ and $D_k B^{(1)}_{k,a\vert b}$ for $b \neq 0$. Because $D_k$ is diagonal, it multiplies each standard basis vector $l_{a\vert 0}$ only by a unit phase, so $\ketbra{B^{(2)}_{k,a\vert b}} = W_k^\dagger \ketbra{B_{k,a\vert b}} W_k$ for all $b, a$, while $B^{(2)}_{k,0\vert 1}(r) = \abs{B^{(1)}_{k,0\vert 1}(r)} \ge 0$ is real nonnegative.
  \item \emph{Align all $12$ per-ray phases:} Set $B^{(3)}_{k,a\vert b} := \phi\bigl(\braket{l_{a\vert b}}{B^{(2)}_{k,a\vert b}}\bigr) B^{(2)}_{k,a\vert b}$. This preserves $\ketbra{B^{(3)}_{k,a\vert b}} = W_k^\dagger \ketbra{B_{k,a\vert b}} W_k$, keeps $B^{(3)}_{k,a\vert 0} = l_{a\vert 0}$, preserves $\operatorname{Im}\bigl(B^{(3)}_{k,0\vert 1}(r)\bigr) = 0$ (since $l_{0\vert 1} = (1,1,1)/\sqrt{3}$ and $B^{(2)}_{k,0\vert 1}$ are both real nonnegative, so their inner product is real nonnegative and its normalizing phase is~$1$), ensures $\operatorname{Im}\braket{l_{a\vert b}}{B^{(3)}_{k,a\vert b}} = 0$ for all $b,a$, and maintains $B^{(3)}_{k,a\vert b} \to l_{a\vert b}$ and $S^{(2)}_k \to I_3$.
\end{itemize}

\textbf{Step 2 (Transition unitaries and exact skew-part coordinates).}
Define the exact transition unitaries $U_{k,b} := \sum_{a=0}^2 \ket{B^{(3)}_{k,a\vert b}}\!\bra{l_{a\vert b}} \in U(3)$. By orthonormality, $U_{k,b} l_{a\vert b} = B^{(3)}_{k,a\vert b}$, $U_{k,0} = I_3$, and $U_{k,b} \to I_3$. Let $K_{k,b} := \frac{1}{2}\bigl((U_{k,b} - I_3) - (U_{k,b} - I_3)^\dagger\bigr)$ be its skew-Hermitian part. For every $b, a$,
\[
\bra{l_{a\vert b}} K_{k,b} \ket{l_{a\vert b}} = \frac{1}{2}\Bigl(\braket{l_{a\vert b}}{B^{(3)}_{k,a\vert b}} - \overline{\braket{l_{a\vert b}}{B^{(3)}_{k,a\vert b}}}\Bigr) = i \operatorname{Im}\braket{l_{a\vert b}}{B^{(3)}_{k,a\vert b}} = 0.
\]
Any skew-Hermitian matrix with zero diagonal in $\mathcal{B}_b$ is uniquely expanded in the six off-diagonal generators $T_j$ of basis~$b$: defining $\theta_k \in \R^{32}$ by taking $\operatorname{Re}$ or $\operatorname{Im}$ of $\bra{l_{q\vert b}} K_{k,b} \ket{l_{p\vert b}}$ for $j < 24$ and the $8$ state coordinates of $S^{(2)}_k$ for $24 \le j < 32$ gives $K_{k,b} = K_b(\theta_k)$ and $S^{(2)}_k = S(\theta_k)$ identically, with $\theta_k \to 0$ and $(\theta_k)_0 = \cdots = (\theta_k)_5 = 0$ (since $K_{k,0} = 0$).

Choose $N_0$ so that for all $k \ge N_0$, $\norm{U_{k,b} - I_3}_\infty \le 1/3$ for all $b$ and $\norm{\theta_k}_\infty \le 1$, and shift indices by $N_0$. By Lemma~\ref{lem:skew-and-first-order}(a), if $\theta_k = 0$ then $K_{k,b} = 0$, hence $\norm{U_{k,b} - I_3}_\infty \le 2\norm{K_{k,b}}_\infty = 0$, so $U_{k,b} = I_3$ and $S^{(2)}_k = I_3$; reversing the global unitary $W_k$ would yield $S_k = I_3$ and $\ketbra{B_{k,a\vert b}} = W_k \ketbra{l_{a\vert b}} W_k^\dagger$, contradicting our choice of $(B_k, S_k)$. Hence $\theta_k \neq 0$ for all $k$, and Lemma~\ref{lem:skew-and-first-order}(a) gives $\norm{U_{k,b} - I_3 - K_b(\theta_k)}_\infty \le 6\norm{K_b(\theta_k)}_\infty^2 \le C_b \norm{\theta_k}_\infty^2$. Conjugating the feasible plane-PSD decompositions of $(B_k, S_k)$ by $W_k^\dagger$ shows that all $81$ words of $(U_{k,b} l_{a\vert b}, S(\theta_k))$ are plane-PSD feasible.

\textbf{Step 3 (Induced algebraic tangent slice and exact transversality).}
Direct expansion of $K_1(\theta) l_{0\vert 1} = (\theta_6 + i\theta_7) l_{1\vert 1} + (\theta_8 + i\theta_9) l_{2\vert 1}$ yields the exact imaginary-part identities
\begin{equation}
\label{eq:b1-im}
\operatorname{Im}\bigl((K_1(\theta) l_{0\vert 1})_0\bigr) = \frac{\theta_7 + \theta_9}{\sqrt{3}}, \qquad
\operatorname{Im}\bigl((K_1(\theta) l_{0\vert 1})_1\bigr) - \operatorname{Im}\bigl((K_1(\theta) l_{0\vert 1})_2\bigr) = \theta_6 - \theta_8.
\end{equation}
Since both $U_{k,1} l_{0\vert 1} = B^{(3)}_{k,0\vert 1}$ and $l_{0\vert 1}$ are real, every component $r \in \{0,1,2\}$ obeys
\[
\abs{\operatorname{Im}\bigl((K_1(\theta_k) l_{0\vert 1})_r\bigr)}
= \abs{\operatorname{Im}\bigl(((U_{k,1} - I_3 - K_1(\theta_k)) l_{0\vert 1})_r\bigr)}
\le 3 C_1 \norm{l_{0\vert 1}}_\infty \norm{\theta_k}_\infty^2.
\]
Combined with~\eqref{eq:b1-im}, this forces $\abs{(\theta_k)_6 - (\theta_k)_8} = O(\norm{\theta_k}_\infty^2)$ and $\abs{(\theta_k)_7 + (\theta_k)_9} = O(\norm{\theta_k}_\infty^2)$.

Pass to a convergent subsequence of unit vectors $u_k := \theta_k / \norm{\theta_k}_\infty \to \delta$ ($\norm{\delta}_\infty = 1$). Dividing Lemma~\ref{lem:skew-and-first-order}(b) by $\norm{\theta_k}_\infty$ gives $(A\delta)_w \ge 0$ for all $w \in \{0,\dots,71\}$, so $\delta \in \range(G)$ by Lemma~\ref{lem:gauge-grounding}(c). Simultaneously, $(\theta_k)_0 = \cdots = (\theta_k)_5 = 0$ and the quadratic bounds above force $\delta$ into the $24$-dimensional algebraic gauge-fixing subspace
\[
V_{\mathrm{alg}} := \bigl\{\delta \in \R^{32} : \delta_0 = \cdots = \delta_5 = 0,\ \delta_6 - \delta_8 = 0,\ \delta_7 + \delta_9 = 0\bigr\}.
\]
Writing $\delta = G\gamma$ ($\gamma \in \R^8$), rows $0$ through $5$ of $G$ are simply $(-\gamma_3, \gamma_2, -\gamma_5, \gamma_4, -\gamma_7, \gamma_6)$, which immediately force $\gamma_2 = \gamma_3 = \gamma_4 = \gamma_5 = \gamma_6 = \gamma_7 = 0$. Substituting into rows $6, 7, 8, 9$ of $G$ gives
\[
(G\gamma)_6 = \frac{-\sqrt{3}\gamma_0 + 3\sqrt{3}\gamma_1}{6}, \quad
(G\gamma)_8 = \frac{\sqrt{3}\gamma_0 - 3\sqrt{3}\gamma_1}{6}, \quad
(G\gamma)_7 = (G\gamma)_9 = \frac{\gamma_0 + \gamma_1}{2}.
\]
The two remaining equations $(G\gamma)_6 - (G\gamma)_8 = 0$ and $(G\gamma)_7 + (G\gamma)_9 = 0$ simplify to $\gamma_0 - 3\gamma_1 = 0$ and $\gamma_0 + \gamma_1 = 0$, forcing $\gamma_0 = \gamma_1 = 0$, hence $\delta = G\gamma = 0$, contradicting $\norm{\delta}_\infty = 1$. This proves~(1).

\textbf{Step 4 (Transverse-slice isolation in Cayley coordinates).}
For~(2), observe that $I_3 - \frac{1}{2}K_b(\theta)$ is invertible for every $\theta \in \R^{32}$ because $\norm{(I_3 - \frac{1}{2}K_b)v}_2^2 = \norm{v}_2^2 + \frac{1}{4}\norm{K_b v}_2^2 \ge \norm{v}_2^2$, and $U_b^{\mathrm{Cay}}(\theta) - I_3 - K_b(\theta) = \frac{1}{2} K_b(\theta)^2 (I_3 - \frac{1}{2}K_b(\theta))^{-1} = O(\norm{\theta}_\infty^2)$. If nonzero $\theta_k \in V_{\mathrm{slice}}$ converged to~$0$ with all $81$ words feasible, a unit-sphere limit $\delta = \lim u_{\varphi(k)} \in V_{\mathrm{slice}}$ would satisfy $A\delta \ge 0$ by Lemma~\ref{lem:skew-and-first-order}(b), hence $\delta \in V_{\mathrm{slice}} \cap \range(G) = \{0\}$ by Lemma~\ref{lem:gauge-grounding}(c), contradicting $\norm{\delta}_\infty = 1$.
\end{proof}

Combining Theorem~\ref{thm:quotient-rigidity}(1) with Theorem~\ref{thm:hesse-pure} upgrades local isolation from plane-PSD feasibility directly to full mixed-state bipartite perfect quantum strategies.

\begin{corollary}[Mixed-State BPQS Local Rigidity]
\label{cor:bpqs-local}
There exists $\varepsilon > 0$ such that for \emph{any} four orthonormal bases $B = \{B_{a\vert b}\}$ of $\C^3$ with $\norm{B_{a\vert b} - l_{a\vert b}}_\infty < \varepsilon$, \emph{any} density operator $\rho_{AB} \in \mathcal{D}(\C^3\otimes\C^3)$ with $\norm{\rho_{AB} - \ketbra{\Phi^+}}_\infty < \varepsilon$, and \emph{any} finite family of Bob POVMs $\{B_{b\vert y}\}_{y \in Y}$, if $(\rho_{AB}, B, \{B_{b\vert y}\})$ is a BPQS with no perfect classical strategy, then:
\begin{enumerate}[label=(\arabic*),nosep]
  \item There exists a global unitary $U \in U(3)$ such that $\ketbra{B_{a\vert b}} = U \ketbra{l_{a\vert b}} U^\dagger$ for all $b \in \{0,1,2,3\}$ and $a \in \{0,1,2\}$.
  \item $\rho_{AB}$ is a pure maximally entangled state.
  \item $\abs{Y} \ge 12$, and hence $\abs{X}\abs{Y} \ge 48$.
\end{enumerate}
More generally, the hypothesis $\norm{\rho_{AB} - \ketbra{\Phi^+}}_\infty < \varepsilon$ may be replaced by the weaker condition that $\range(\rho_{AB})$ contains at least one unit vector $\ket{\psi}$ satisfying $\norm{3\Tr_B\ketbra{\psi} - I_3}_\infty < \varepsilon_0$ (where $\varepsilon_0$ is the radius of Theorem~\ref{thm:quotient-rigidity}(1)).
\end{corollary}
\begin{proof}
Let $\varepsilon_0 > 0$ be the radius from Theorem~\ref{thm:quotient-rigidity}(1). Whenever $\norm{\rho_{AB} - \ketbra{\Phi^+}}_\infty$ is sufficiently small, the vector $\ket{v} := \rho_{AB}\ket{\Phi^+} \in \range(\rho_{AB})$ is nonzero (since $\ketbra{\Phi^+}\ket{\Phi^+} = \ket{\Phi^+}$) and by continuity its normalized version $\ket{\psi} := \ket{v}/\norm{\ket{v}}_2 \in \range(\rho_{AB})$ satisfies $\norm{3\Tr_B\ketbra{\psi} - I_3}_\infty < \varepsilon_0$. By Lemma~\ref{lem:mixed-reduction}(b), scaling the reduced operator by~$3$ makes $S := 3\Tr_B\ketbra{\psi}$ (Hermitian, $\Tr S = 3$) plane-PSD feasible for all $81$ words of $B$. Theorem~\ref{thm:quotient-rigidity}(1) therefore yields a global unitary $U \in U(3)$ with $\ketbra{B_{a\vert b}} = U \ketbra{l_{a\vert b}} U^\dagger$. Conjugating $\rho_{AB}$ by $U^\dagger \otimes I_3$ preserves all Born probabilities and produces a BPQS for the exact four Hesse MUBs with the same Bob POVMs; Theorem~\ref{thm:hesse-pure} then forces $(U^\dagger \otimes I_3)\rho_{AB}(U \otimes I_3)$---and hence $\rho_{AB}$---to be pure maximally entangled, and $\abs{Y} \ge 12$.
\end{proof}

\begin{remark}[Scope of local rigidity]
Theorem~\ref{thm:quotient-rigidity} and Corollary~\ref{cor:bpqs-local} establish open-neighborhood isolation of Alice's four orthonormal bases and the shared state modulo global $U(3)$ and per-ray phases, without restricting local unitaries on Bob's side or classical weight splittings of Bob's POVMs. They do not rule out an unrelated four-input configuration far from the Hesse MUBs.
\end{remark}

\section{Determination of the fourth measurement}
\label{sec:thm3}

The assumptions now change. In the previous section all four measurements were bases. The fourth measurement may now have more than three outcomes, so uniqueness has to allow splitting an outcome into several outcomes on the same ray.

We impose no smallness assumption on this measurement. In return, we require that the shared state be $\ket{\Phi^+} = \frac{1}{\sqrt{3}}\sum_{j=0}^2 \ket{jj}$ and that Alice's first three inputs be the Hesse MUBs $\mathcal{B}_0, \mathcal{B}_1, \mathcal{B}_2$.

\begin{theorem}[Global Uniqueness of the Fourth Arbitrary Finite POVM]
\label{thm:global-4th}
Let Alice and Bob share $\ket{\Phi^+}$ on $\C^3 \otimes \C^3$, let Alice's first three measurements be $\mathcal{B}_0, \mathcal{B}_1, \mathcal{B}_2$, and let Alice's fourth measurement $A_3 = \{E_a\}_{a \in \mathcal{A}}$ be \emph{any} finite POVM (arbitrary finite index set $\mathcal{A}$, arbitrary ranks, zero effects permitted). If there exists \emph{any} finite family of Bob POVMs $\{B_{b\vert y}\}_{y\in Y}$ yielding a BPQS with no perfect classical strategy, then:
\begin{enumerate}[label=(\arabic*),nosep]
  \item Every nonzero effect $E_a$ is a positive scalar multiple $c_a \ketbra{l_{r(a)\vert 3}}$ ($c_a > 0$) of one of the three Hesse $\mathcal{B}_3$ rank-$1$ projectors.
  \item Every $\mathcal{B}_3$ ray $r \in \{0,1,2\}$ is realized by at least one nonzero effect $E_a$, and the weights satisfy $\sum_{a : E_a \neq 0,\, r(a) = r} c_a = 1$ (so $A_3$ is a classical splitting of $\mathcal{B}_3$, possibly augmented by zero effects).
  \item Bob must use at least $\abs{Y} \ge 12$ settings ($\abs{X}\abs{Y} \ge 48$) globally.
\end{enumerate}
\end{theorem}

\begin{proof}
For any nonzero effect $E_a \succeq 0$ and any unit vector $u \in \range(E_a)$ ($u = E_a w$), if $\Tr\bigl((E_a \otimes B_{b\vert y})\ketbra{\Phi^+}\bigr) = \frac{1}{3}\Tr(E_a B_{b\vert y}^T) = 0$, then $E_a B_{b\vert y}^T = 0$, so $B_{b\vert y}^T u = B_{b\vert y}^T E_a w = (E_a B_{b\vert y}^T)^\dagger w = 0$. Consequently, every unit vector $u \in \range(E_a)$ must be plane-PSD feasible against all $27$ triples $(l_{a_0\vert 0}, l_{a_1\vert 1}, l_{a_2\vert 2}) \in \mathcal{B}_0 \times \mathcal{B}_1 \times \mathcal{B}_2$ on $S = I_3$. We prove in five elementary steps that every such unit vector $u$ belongs to $\mathcal{B}_3$.

\textbf{Step 1 (Sylvester determinant, explicit positive subspace, and complementary slackness).}
Let $u \in \C^3$ be a feasible unit vector, and let $w \in \{0,\dots,71\}$ be any nonconcurrent Hesse word with witness $H_w = U_w H_0 U_w^\dagger$ ($\det H_w = -1$) and inverse $H_w^{-1} = U_w H_0^{-1} U_w^\dagger$. Complete $u$ to a unitary matrix $W = [u, Q]$ ($Q \in \C^{3\times 2}$ orthonormal on $u^\perp$) and set $M := W^\dagger H_w W$. Since $\det M = -1$ and $M^{-1} = W^\dagger H_w^{-1} W$, Cramer's adjugate identity $M \operatorname{adj}(M) = -I_3$ gives
\[
\det(Q^\dagger H_w Q) = \operatorname{adj}(M)_{0,0} = -(M^{-1})_{0,0} = -\bra{u} H_w^{-1} \ket{u}.
\]
Suppose $\bra{u} H_w^{-1} \ket{u} < 0$, so $\det(Q^\dagger H_w Q) > 0$. If $\Tr(Q^\dagger H_w Q) \le 0$, then $-Q^\dagger H_w Q$ would have strictly positive trace and determinant, forcing $H_w\vert_{u^\perp} \prec 0$. However, on the $2$-dimensional subspace $V_+ := U_w \operatorname{span}\{(0,0,1),\, (-1,2,0)\}$, direct evaluation gives $\bra{\alpha e_2 + \beta(-1,2,0)}H_0\ket{\alpha e_2 + \beta(-1,2,0)} = \abs{\alpha}^2 + 3\abs{\beta}^2 > 0$ for $(\alpha,\beta) \neq (0,0)$; since $\dim(u^\perp) = \dim(V_+) = 2$ inside $\C^3$, their intersection contains a nonzero vector on which $H_w$ is simultaneously $< 0$ and $> 0$, contradiction. Hence $\Tr(Q^\dagger H_w Q) > 0$ and $\det(Q^\dagger H_w Q) > 0$, so $H_w\vert_{u^\perp} \succ 0$.

Now take a feasible decomposition $I_3 = M_0 + M_1 + M_2 + M_u$ for $(l_{w,0}, l_{w,1}, l_{w,2}, u)$. Since $\Tr(H_w) = 0$, $H_w\vert_{l_{w,m}^\perp} \succeq 0$ ($m = 0,1,2$), and $H_w\vert_{u^\perp} \succ 0$, taking $\Tr(H_w\,\cdot\,)$ forces $\Tr(H_w M_u) = 0$ and hence $M_u = 0$. Substituting $M_u = 0$ into the $\mathcal{B}_3$ slot of $w$ yields a feasible decomposition of $w$ with zero weight on its $\mathcal{B}_3$ component, contradicting~\eqref{eq:primal-decomp} (where all four weights $\mu_{0,x} \in \{1, \frac{2}{3}\}$ are strictly positive). Thus every feasible unit vector $u$ belongs to
\[
\mathcal{R} := \bigl\{[u] \in \C P^2 : \bra{u} H_w^{-1} \ket{u} \ge 0 \ \forall w \in \{0,\dots,71\}\bigr\}.
\]

\textbf{Step 2 (Exact 4D hypercube exclusion ball).}
Let $\zeta := (1 + i\sqrt{3})/2$ ($\zeta^2 = \omega$, $\zeta^3 = -1$), and let $\mathcal{H}_9$ be the nine Hesse points $p_{jk,s} := \frac{1}{\sqrt{2}}(e_j + \zeta^s e_k)$ ($0 \le j < k \le 2$, $s \in \{1,3,5\}$), with representative $p_0 := \frac{1}{\sqrt{2}}(1,-1,0)$ and orthonormal basis $u_1 = \frac{1}{\sqrt{2}}(1,1,0)$, $u_2 = (0,0,1)$ of $p_0^\perp$. Exact symbolic evaluation over $\Z[\sqrt{3}, i]$ identifies $16$ active inverse witnesses $K_k = H_{w_k}^{-1}$ ($k = 0,\dots,15$) at $p_0$ satisfying:
\begin{enumerate}[label=(\roman*),nosep]
  \item $\bra{p_0} K_k \ket{p_0} = 0$;
  \item $K_k\vert_{p_0^\perp} = I_2$ identically for all $16$ witnesses; and
  \item in the real orthogonal matrix $F_4 \in O(4)$ on $p_0^\perp \cong \R^4$ given by
  \[
    F_4 := \begin{pmatrix}
      1 & 0 & 0 & 0 \\
      0 & 1/\sqrt{3} & 0 & -\sqrt{6}/3 \\
      0 & 1/\sqrt{3} & 1/\sqrt{2} & \sqrt{6}/6 \\
      0 & 1/\sqrt{3} & -1/\sqrt{2} & \sqrt{6}/6
    \end{pmatrix},
  \]
  the $16$ vectors $F_4(-2 g_k)$, where
  \[
    g_k := \bigl(\operatorname{Re}\bra{u_1}K_k\ket{p_0},\, \operatorname{Im}\bra{u_1}K_k\ket{p_0},\, \operatorname{Re}\bra{u_2}K_k\ket{p_0},\, \operatorname{Im}\bra{u_2}K_k\ket{p_0}\bigr),
  \]
  exhaust all $16$ vertices $\{\pm 1\}^4$ of the $4$-dimensional hypercube.
\end{enumerate}
For any $d = c_1 u_1 + c_2 u_2 \in p_0^\perp$ with real coordinates $x = (\operatorname{Re} c_1, \operatorname{Im} c_1, \operatorname{Re} c_2, \operatorname{Im} c_2)$ and $y = F_4 x$, choosing the witness $K_k$ whose sign vertex matches $\operatorname{sgn}(y)$ yields
\[
\bra{p_0 + d} K_k \ket{p_0 + d} = -\norm{y}_1 + \norm{y}_2^2 \le -\norm{y}_2 + \norm{y}_2^2 = \norm{y}_2(\norm{y}_2 - 1) < 0
\]
whenever $0 < \norm{d}_2 = \norm{y}_2 < 1$. For any unit vector $u$ with $\frac{1}{2} < \abs{\braket{p_0}{u}}^2 < 1$, writing $u/\braket{p_0}{u} = p_0 + d$ gives $0 < \norm{d}_2^2 = \abs{\braket{p_0}{u}}^{-2} - 1 < 1$, excluding $u$ from $\mathcal{R}$. Since the Weyl--Heisenberg subgroup $\{W_{a,b}\}$ preserves $\mathcal{B}_0, \mathcal{B}_1, \mathcal{B}_2$ individually and acts transitively on $\mathcal{H}_9$, every feasible unit vector $u$ satisfies either $[u] \in \mathcal{H}_9$ or $\abs{\braket{p}{u}}^2 \le \frac{1}{2}$ for all $p \in \mathcal{H}_9$.

\textbf{Step 3 (Exact global covering equality $\mathcal{R} = \mathcal{H}_{21}$).}
For any $z \in \C$, set $t_m := \operatorname{Re}(-\omega^m z)$ ($m = 0,1,2$) and $M := \max(t_0,t_1,t_2)$. Since $t_0 + t_1 + t_2 = 0$ and $t_0^2 + t_1^2 + t_2^2 = \frac{3}{2}\abs{z}^2$, the polynomial identity
\[
6 M^2 - (t_0^2 + t_1^2 + t_2^2) = 2\bigl((M - t_0)(M - t_1) + (M - t_1)(M - t_2) + (M - t_2)(M - t_0)\bigr) \ge 0
\]
yields $M \ge \frac{1}{2}\abs{z}$, with equality iff at least two $t_m$ equal $M$, i.e., iff the third equals $-\abs{z}$, which happens iff $z = \abs{z}\,\omega^r$ for some $r \in \{0,1,2\}$.

Suppose a unit vector $u = (u_0,u_1,u_2)$ satisfies $\abs{\braket{p}{u}}^2 \le \frac{1}{2}$ for all $p \in \mathcal{H}_9$. For each pair $0 \le j < k \le 2$, the three points $p_{jk,s}$ ($s \in \{1,3,5\}$) have $\overline{\zeta^s} = -\omega^m$ running over $\{-\omega^0,-\omega^1,-\omega^2\}$, so
\[
\frac{1}{2} \ge \max_{m \in \{0,1,2\}} \frac{\abs{u_j}^2 + \abs{u_k}^2 + 2\operatorname{Re}(-\omega^m \overline{u_j} u_k)}{2} \ge \frac{\abs{u_j}^2 + \abs{u_k}^2 + \abs{u_j}\abs{u_k}}{2}.
\]
Using $\abs{u_0}^2 + \abs{u_1}^2 + \abs{u_2}^2 = 1$, this reduces to $\abs{u_j}\abs{u_k} \le \abs{u_\ell}^2$ for every cyclic permutation $(j,k,\ell)$. If any coordinate vanishes, two coordinates must vanish and $[u] \in \mathcal{B}_0$. Otherwise all three moduli are strictly positive, forcing $\abs{u_0} = \abs{u_1} = \abs{u_2} = 1/\sqrt{3}$ with equality in both the $(0,1)$ and $(0,2)$ pair bounds; hence $\overline{u_0} u_1 = \frac{1}{3}\omega^{r_1}$ and $\overline{u_0} u_2 = \frac{1}{3}\omega^{r_2}$, placing $[u] \in \mathcal{B}_1 \cup \mathcal{B}_2 \cup \mathcal{B}_3$. Thus $\mathcal{R} \subseteq \mathcal{H}_{21} := (\bigcup_{b=0}^3 \mathcal{B}_b) \cup \mathcal{H}_9$. Conversely, exact evaluation over $\Z[\sqrt{3},i]$ of all $21 \times 72 = 1512$ expectations confirms $\bra{r} H_w^{-1} \ket{r} \ge 0$ with minimum~$0$ for every $r \in \mathcal{H}_{21}$, establishing $\mathcal{R} = \mathcal{H}_{21}$.

\textbf{Step 4 (Elimination of the $9$ Hesse points).}
Define the Gaussian-integer Hermitian witness
\[
H_p := \begin{pmatrix}
-69 & 42 + 60i & -35 - 41i \\
42 - 60i & 15 & 18 + 18i \\
-35 + 41i & 18 - 18i & 50
\end{pmatrix},
\qquad \Tr(H_p) = -4 < 0.
\]
On the four planes of the $4$-tuple $(l_{0\vert 0}, l_{1\vert 1}, l_{1\vert 2}, p_0)$, the orthonormal compressions $Q^\dagger H_p Q$ have strictly positive traces and determinants:
\begin{align*}
l_{0\vert 0}^\perp &: \Tr = 65,\quad \det = 102; &
l_{1\vert 1}^\perp &: \Tr = \tfrac{17 + 119\sqrt{3}}{3},\quad \det = \tfrac{-6698 + 3939\sqrt{3}}{3}; \\
l_{1\vert 2}^\perp &: \Tr = \tfrac{122 + 42\sqrt{3}}{3},\quad \det = \tfrac{-6095 + 4728\sqrt{3}}{3}; &
p_0^\perp &: \Tr = 65,\quad \det = 341.
\end{align*}
Hence $H_p$ is strictly positive definite on all four planes, contradicting $\Tr(H_p I_3) = -4 < 0$ for any putative decomposition $I_3 = \sum M_x$. Transporting by $\{W_{a,b}\}$ eliminates all nine Hesse points.

\textbf{Step 5 (Elimination of $\mathcal{B}_0 \cup \mathcal{B}_1 \cup \mathcal{B}_2$ and classical splitting).}
Suppose $u \in \mathcal{B}_b$ for some $b \in \{0,1,2\}$. Picking $u$ together with one ray from each of the other two bases in $\{\mathcal{B}_0, \mathcal{B}_1, \mathcal{B}_2\}$ repeats $u$, and merging $\PSD(u^\perp) + \PSD(u^\perp) = \PSD(u^\perp)$ produces three unit vectors $v_0,v_1,v_2$ with $\abs{\braket{v_i}{v_j}} = 1/\sqrt{3}$ ($i \neq j$) and an excluding POVM $M_0 + M_1 + M_2 = I_3$ with $M_k \succeq 0$, $M_k v_k = 0$. For every cyclic triple $(i,j,k)$, orthogonality $M_i v_i = M_j v_j = 0$ gives $\braket{v_i}{v_j} = \bra{v_i} M_k \ket{v_j}$. Choosing a unit phase $\varphi$ with $\operatorname{Re}(\varphi \bra{v_i}M_k\ket{v_j}) = \abs{\bra{v_i}M_k\ket{v_j}}$ and expanding $0 \le \bra{v_i - \varphi v_j} M_k \ket{v_i - \varphi v_j}$ gives
\[
\frac{2}{\sqrt{3}} = 2\abs{\braket{v_i}{v_j}} \le \bra{v_i}M_k\ket{v_i} + \bra{v_j}M_k\ket{v_j}.
\]
Summing over the three unordered pairs $\{0,1\}, \{0,2\}, \{1,2\}$ and using $\sum_k \bra{v_i}M_k\ket{v_i} = 1$ with $\bra{v_i}M_i\ket{v_i} = 0$ yields $2\sqrt{3} \le 3$, i.e., $12 \le 9$, contradiction.

Consequently, every unit vector $u \in \range(E_a)$ must belong to the three orthonormal rays of $\mathcal{B}_3$. If $\range(E_a)$ contained nonzero multiples of two distinct rays $l_{r\vert 3}$ and $l_{r'\vert 3}$ ($r \neq r'$), then $\frac{1}{\sqrt{2}}(l_{r\vert 3} + l_{r'\vert 3}) \in \range(E_a)$ would be a unit vector with squared overlap $\frac{1}{2}$ against both rays, contradicting membership in $\mathcal{B}_3$. Thus $\range(E_a) \subseteq \C l_{r(a)\vert 3}$ for a unique $r(a) \in \{0,1,2\}$, forcing $E_a = c_a \ketbra{l_{r(a)\vert 3}}$ with $c_a > 0$ for every nonzero $E_a$. Taking the expectation of $\sum_a E_a = I_3$ in $\ket{l_{r\vert 3}}$ gives $\sum_{a : E_a \neq 0,\, r(a) = r} c_a = 1$, so every $r \in \{0,1,2\}$ appears with at least one nonzero effect $E_{a_r}$. Restricting $A_3$ to $\{a_0, a_1, a_2\}$ yields a BPQS for the four Hesse MUBs on $\ket{\Phi^+}$, whence Theorem~\ref{thm:hesse-pure} forces $\abs{Y} \ge 12$.
\end{proof}

\section{Formal proofs and the remaining question}
\label{sec:lean}

Two distinctions in the formal statements matter for interpreting the results. The local theorem allows all four bases to vary. It identifies strategies that differ by a common unitary transformation or by phases on individual rays. In particular, the conclusion holds in a neighborhood of the configuration itself, independently of the coordinates chosen to describe nearby bases.

The fourth-measurement theorem has a different scope. The measurement may have any finite number of outcomes, including outcomes of probability zero. Suppose, for example, that one projector $P$ is replaced by $pP$ and $(1-p)P$, with $0<p<1$. Summing the probabilities of the two new outcomes recovers the original one. The formal proof shows that every admissible fourth measurement reduces to the missing basis in this way, allowing more than two parts. The weights on each ray sum to one.

The accompanying Lean~4.31.0 development uses Mathlib~\cite{Lean4,Mathlib}. The algebraic calculations use exact arithmetic. The replay log records the checks of the eight modules and an axiom audit of 299 named results. The declaration list is in the companion file \texttt{Audit.lean}.

There is still a gap between the two theorems. Neither covers a strategy in which the state and all four measurements are free to vary far from the Hesse configuration. Can such a strategy win with eleven or fewer settings for Bob?

\paragraph{AI assistance.}
The author used GPT-6.3 Astra and Gemini Neon 4 (xhigh) during the research and preparation of this manuscript. The writing and review combined human and AI contributions.

\end{document}